\documentclass[11pt,a4paper]{article}
\usepackage[inner=26mm,outer=26mm,top=25mm,bottom=25mm,headheight=22pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,xcolor,graphicx,fancyhdr,fancyvrb}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage{amsfonts,amssymb}
\usepackage{titlesec}
\definecolor{ink}{HTML}{172F42}
\definecolor{pine}{HTML}{006258}
\definecolor{slate}{HTML}{426070}
\definecolor{navy}{HTML}{154E74}
\definecolor{light}{HTML}{B1C6CB}
\usepackage[colorlinks=true,urlcolor=navy,linkcolor=navy,citecolor=pine,bookmarksopen=true,bookmarksnumbered=true]{hyperref}
\title{Primitive weird numbers with a prescribed number of distinct prime factors}
\author{Gianluca Amato, Maximilian F. Hasler, Giuseppe Melfi, Maurizio Parton}
\date{23 December 2026}
\hypersetup{pdftitle={Primitive weird numbers with a prescribed number of distinct prime factors},pdfsubject={A conditional solution of Erdős problem 470(ii) under the Riemann hypothesis},pdfauthor={Gianluca Amato, Maximilian F. Hasler, Giuseppe Melfi, Maurizio Parton},pdfkeywords={Riemann hypothesis, primitive weird numbers, primes in short intervals, divisor sums}}
\newcommand{\running}{Primitive weird numbers under RH}
\renewcommand{\headrule}{\hbox to\headwidth{\color{light}\leaders\hrule height .55pt\hfill}}
\fancypagestyle{start}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\color{ink}\sffamily\bfseries\fontsize{17.3}{20.4}\selectfont}{\textcolor{pine}{\thesection}}{.65em}{}
\titlespacing*{\section}{0pt}{0pt}{8pt}
\titleformat{\subsection}{\color{navy}\sffamily\bfseries\fontsize{12.7}{15.3}\selectfont}{\thesubsection}{.7em}{}
\titlespacing*{\subsection}{0pt}{7pt}{3pt}
\newtheoremstyle{study}{5pt}{6pt}{\normalfont}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{study}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newcommand{\lead}[1]{\par\noindent\textbf{\color{ink}#1.}\enspace}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\meas}{\operatorname{meas}}
\newcommand{\Real}{\operatorname{Re}}

\newcommand{\pg}[1]{\clearpage\renewcommand{\running}{#1}}
\newcommand{\lightline}{\par\noindent{\color{light}\rule{\linewidth}{.6pt}}\par}
\newcommand{\captiontext}[1]{{\sffamily\small\color{slate}#1\par}}
\newcommand{\pnote}[1]{\vfill\lightline\captiontext{#1}}
\newcommand{\fl}[1]{\left\lfloor#1\right\rfloor}
\newcommand{\R}{\mathbb R}

\newcommand{\spacingfactor}[1]{\linespread{#1}\selectfont}
\begin{document}
\setlength{\abovedisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\belowdisplayskip}{5pt plus 2pt minus 1pt}
\setlength{\abovedisplayshortskip}{2pt}
\setlength{\belowdisplayshortskip}{4pt}
\begingroup
\setlength{\parskip}{3pt plus .5pt minus .8pt}
\thispagestyle{start}
\pdfbookmark[1]{Main theorem}{start}
{\sffamily\small\bfseries\color{pine}ERDŐS PROBLEM 470(ii)\par}
\vspace{2pt}
{\sffamily\bfseries\fontsize{22.5}{26.8}\selectfont\color{ink}Primitive weird numbers with a prescribed\\number of distinct prime factors\par}
\vspace{4pt}
{\sffamily\bfseries\color{navy}Gianluca Amato\enspace\textperiodcentered\enspace Maximilian F. Hasler\enspace\textperiodcentered\enspace Giuseppe Melfi\enspace\textperiodcentered\enspace Maurizio Parton\par}
\vspace{3pt}
{\small\textbf{Abstract.} Assuming the Riemann hypothesis (RH), we prove that there are infinitely many primitive weird numbers. More precisely, for every integer \(k\ge3\) we construct one of the form \(2^{13}s_1\cdots s_{k-1}\), where the \(s_i\) are distinct odd primes. We vary two successive primes and control the overlap of the resulting short intervals to apply a mean square estimate for primes. The main theorem has been fully formalized and verified in Lean 4 using a variant of the proof presented here.\par}

\subsection*{The question}
Write \(\sigma(N)=\sum_{d\mid N}d\). A positive integer \(N\) is \emph{abundant} if \(\sigma(N)>2N\) and \emph{deficient} if \(\sigma(N)<2N\). An abundant number is \emph{weird} if no subset of its proper positive divisors sums to \(N\). It is \emph{primitive weird} if it is weird and no proper divisor is weird.

Benkoski and Erdős \cite[pp.~621--622]{BE} suggested that infinitely many weird numbers have all proper divisors deficient. For weird \(N\) this is equivalent to primitivity \cite[Proposition~4.1]{AHMP}. Indeed, a sum representing \(d\mid N\) would scale by \(N/d\) to one representing \(N\), so any nondeficient divisor of \(N\) is weird.

Melfi \cite[p.~509]{M} proved infinitude for the family \(2^hpq\) with \(p,q\) prime, assuming that consecutive primes eventually satisfy \(p_{j+1}-p_j<0.1\sqrt{p_j}\). Our earlier constructions \cite{AHMP16} allowed more factors. A search near a threshold gave examples for every \(3\le k\le16\) \cite[Remark~4.6]{AHMP}.

\lightline
\begin{theorem}\label{main}
Assume RH for the Riemann zeta function. For each integer \(k\ge3\) there exist distinct odd primes \(s_1,\ldots,s_{k-1}\) such that
\[
             N=2^{13}s_1\cdots s_{k-1}
\]
is weird and every proper divisor of \(N\) is deficient. Varying \(k\) thus gives infinitely many primitive weird numbers.
\end{theorem}
\lightline

\subsection*{Why the range starts at three}
A prime power is deficient. For odd \(N\) with two distinct prime factors, \(\sigma(N)/N<\tfrac32\cdot\tfrac54<2\). If \(N=2^hp^e\) is abundant with \(p\) an odd prime, then \(2<(2-2^{-h})p/(p-1)\), so \(p<2^{h+1}\). Write \(p\) as a sum of distinct powers of two up to \(2^h\). Add \(2^jp\) for \(0\le j<h\) to get \(p+(2^h-1)p=2^hp\). Scaling by \(p^{e-1}\) gives a representation of \(N\) (compare \cite[p.~620]{BE}).

\subsection*{The main idea}
We multiply by one prime at a time, keeping the product deficient until the last step. Two bounds on sums of small divisors then rule out a representation. Controlling overlaps between short intervals lets us continue for arbitrarily many steps.

\pnote{\textbf{Guide to the proof.} Sections \ref{mechanism}--\ref{short} treat \(3\le k\le9\), and Sections \ref{tuning}--\ref{length} treat \(k=10,11\). Section \ref{assemble} reduces \(k\ge12\) to Lemma \ref{choice}, proved in Sections \ref{sparse}--\ref{cover}. Appendices \ref{cert} and \ref{analytic} give the prime certificates and the mean square estimate.}
\par\endgroup
\pg{Deficiency and abundance}\spacingfactor{1.095}
\section{How to make the last prime work}\label{mechanism}

Start with \(70\). Its proper divisors \(1,2,5,7,10,14,35\) sum to \(74\). To select a subset summing to \(70\), one would have to leave out a subset summing to \(4\). Yet the divisors at most \(4\) sum to just \(3\). The following test uses this complement argument, as in \cite[Lemma~2]{M}, \cite[Lemma~2.1]{AHMP16} and \cite[Proposition~4.2]{AHMP}.

\begin{lemma}[The excess test]\label{excess}
Let \(E=\sigma(N)-2N>0\). If \(\sum_{d\mid N,\,d\le E}d<E\), then \(N\) is weird.
\end{lemma}
\begin{proof}
The proper divisors sum to \(N+E\). A representation of \(N\) would leave a sum of \(E\). Each omitted divisor would be at most \(E\), yet even the sum of all divisors at most \(E\) falls short.
\end{proof}

\subsection*{A threshold with two uses}
For a deficient integer \(m\), set \(S=\sigma(m)\), \(D=2m-S>0\) and \(X=S/D\). This is the \emph{center} of \(m\) in \cite[Definition~2.4]{AHMP}. The threshold criterion goes back to Dickson \cite{Dickson} (see \cite[Proposition~2.3]{AHMP}). For a prime \(p\nmid m\), multiplicativity gives
\[
  \sigma(mp)=(p+1)S,\qquad 2mp-\sigma(mp)=Dp-S=D(p-X).
\]
To continue the construction, take \(p>X\). The new threshold is
\begin{equation}\label{R}
 R(X,p)=\frac{X(p+1)}{p-X}=X+\frac{X(X+1)}{p-X}.
\end{equation}
To finish, take a fresh prime \(q<X\). The number \(N=mq\) is abundant, with excess \(E=S-Dq\). Thus the position of \(q\) fixes exactly how much the omitted divisors would have to sum to.

\IfFileExists{threshold.pdf}{\begin{center}\includegraphics[width=.94\linewidth]{threshold.pdf}\end{center}
\captiontext{Figure 1. The short interval on the left will prescribe the excess. Distances are schematic.}}{}

\subsection*{Why the resulting number is primitive}
Write \(p^e\Vert N\) when \(p^e\mid N\) and \(p^{e+1}\nmid N\). It suffices to test the divisor \(N/q\) below. For abundant \(N\) this is the criterion of \cite[Lemma~2.2]{AHMP16} and \cite[Corollary~2.7]{AHMP}.
\begin{lemma}\label{delete}
Suppose \(N=mq\), where \(m\) is deficient, \(q\) is the largest prime factor of \(N\), \(q\nmid m\), and \(q+1\ge \sigma(p^e)\) for every \(p^e\Vert N\). Then every proper divisor of \(N\) is deficient.
\end{lemma}
\begin{proof}
Writing \(I(N)=\sigma(N)/N\), one has \(I(N/p)=I(N)(1-1/\sigma(p^e))\) for \(p^e\Vert N\), by the geometric sum. Thus \(I(N/p)\le I(N/q)=I(m)<2\). Every proper divisor divides some \(N/p\), and \(I(v)=\sum_{d\mid v}1/d\) increases under divisibility.
\end{proof}
Throughout the proof the odd part is squarefree and \(q>16383=\sigma(2^{13})\), so only the deficiency of \(m\) and the ordering of the primes need checking.

\pg{Small divisors}\spacingfactor{1.14}
\section{Controlling two sums of small divisors}\label{cuts}

Let \(F_m(W)=\sum_{d\mid m,\,d<W}d\), with a \emph{strict} cutoff. Suppose we aim for \(0.95U\le E<0.98U\). A divisor of \(mq\) at most \(E\) either divides \(m\), or is \(q\) times a divisor of \(m\). If \(qV>0.98U\), an upper bound for their sum is
\[
                    F_m(U)+qF_m(V).
\]
We will keep both \(F_m(U)/U\) and \(F_m(V)/V\) below \(0.46\), and arrange \(qV\) close to \(U\). The two terms will then fit comfortably below \(E\).

\subsection*{Which cutoffs to use}
Fix \(u=36979\) and \(m_0=2^{13}\cdot36979\cdot41729\cdot99689\). With distinct new primes \(p_1,\ldots,p_j\), write \(m_j=m_0p_1\cdots p_j\). The letters \(S_j,D_j,X_j\) refer to \(m_j\) as in Section \ref{mechanism}. Set
\[
 U_j=u\prod_{i\le j}p_i,\qquad
 W_j^{(e)}=u\!\!\prod_{\substack{i\le j\\i\equiv e\pmod 2}}\!\!p_i
 \quad(e=0,1).
\]
The cutoff \(U_j\) grows at every step. The other two take turns. For instance, at step four they are \(up_2p_4\) and \(up_1p_3\). At the final step we use the one that did not just grow.

Why this particular \(m_0\)? It is close to perfect, with deficit \(16\), so the first threshold is already large. At the same time the sum of its divisors below \(u\) is only \(16383<0.444u\). We need both properties. The lemma below measures how much of this margin is used at each step.
\begin{lemma}\label{cost}
Define
\[
 C_i=\frac{p_i}{\prod_{h<i,\, h\not\equiv i\pmod 2}p_h},\qquad
 b_i=\frac{S_0}{uC_i}\prod_{h<i}(1+1/p_h).
\]
If \(C_i>u\) for \(1\le i\le j\), then for each of the three cutoffs \(W=U_j,W_j^{(0)},W_j^{(1)}\),
\begin{equation}\label{mass}
 \frac{F_{m_j}(W)}{W}\le\frac{16383}{u}+\sum_{i=1}^{j} b_i .
\end{equation}
\end{lemma}
\begin{proof}
Initially the divisors below \(u\) are the powers of two, summing to \(16383\). The strict cutoff matters here because \(u\) itself divides \(m_0\). At a step with \(p=p_i\), the unchanged cutoff is less than \(p\) by \(C_i>u\), so it acquires no new divisors. For a cutoff that grows from \(W\) to \(pW\),
\[
 F_{mp}(pW)\le \sigma(m)+pF_m(W),\qquad m=m_{i-1}.
\]
After division by \(pW\), the extra term is \(S_{i-1}/(pW)\). For the growing parity cutoff this equals \(b_i\) since \(S_{i-1}=S_0\prod_{h<i}(p_h+1)\). For the larger cutoff \(U_{i-1}\) it is at most \(b_i\). Induction proves \eqref{mass}.
\end{proof}

\pnote{\textbf{Why alternate?} The smaller cutoff has to be comparable to \(U_j/q\). Alternating the primes leaves precisely the product that can be adjusted by our last choice above the threshold. Section \ref{tuning} makes this identity explicit.}

\pg{The input from RH}
\section{What we need to know about primes}\label{input}

Write \(\theta(y)=\sum_{p\le y}\log p\), where \(p\) runs through the primes. All logarithms are natural unless a base is indicated. All terminating decimals denote exact rationals. A difference of \(\theta\) is a weighted prime count. A positive difference gives a prime, and a difference larger than \(M\) up to \(B\) gives more than \(M/\log B\) primes.

\begin{proposition}[Mean square estimate]\label{variance}
Assume RH. For \(x\ge10^{13}\), \(0<\delta\le10^{-13}\) and \(\delta x\ge3\), one has
\begin{equation}\label{var}
 \int_1^x\! |\theta((1+\delta)y)-\theta(y)-\delta y|^2\,\dd y
 \le 202\,\delta x^2\log^2 x .
\end{equation}
\end{proposition}
This is the only use of RH. This type of estimate goes back to Selberg \cite{Selberg}. See also the multiplicative form in Saffari and Vaughan \cite[Lemma~5]{SV}. Cully-Hugill and Dudek \cite[Theorem~1, arXiv v2]{CD} state \eqref{var} for \(x\ge10^8\) and \(0<\delta\le10^{-8}\). In our range Chirre and Hagen \cite[Theorem~3]{CH} state the sharper bound \(2.5571\,\delta x^2\log^2(2.0001/\delta)\), with \(2.0001/\delta<x\). Appendix \ref{analytic} gives a direct proof of \eqref{var} in the range we need.

\subsection*{A prime in a specified interval}
The integrand measures how far the weighted prime count falls from the length of the interval. If a whole interval contains too few primes, then so do many shorter intervals inside it.

\begin{lemma}\label{band}
Let \(H=B-A>0\), \(A\ge5B/6\). Suppose \(x=B\) and \(\delta=3H/(4B)\) satisfy the conditions of Proposition \ref{variance}. Under RH, if
\(H^2>38784 B\log^2 B\), then \(\theta(B)-\theta(A)>H/2\).
\end{lemma}
\begin{proof}
For \(A\le y\le A+H/4\), \((y,(1+\delta)y]\subset(A,B]\) and \(\delta y\ge5H/8\). If \(\theta(B)-\theta(A)\le H/2\), the integral in \eqref{var} is at least \((H/4)(H/8)^2=H^3/256\). Compare this with \(202(3H/4)B\log^2 B\).
\end{proof}

\subsection*{The final prime is always available}
Assume RH. We have \(S_0=16383\cdot36980\cdot41730\cdot99690=2520346886620758000\), so \(6\cdot10^{13}<S_0/u<10^{14}\). Suppose the appended primes satisfy \(\prod_{i\le n}(1+1/p_i)<2\), as we will check for each chain. Then, writing \(S=S_n,D=D_n,X=X_n,U=U_n\),
\[
       5\cdot10^{-15}<\frac U S=\frac{u}{S_0\prod_{i\le n}(1+1/p_i)}<2\cdot10^{-14}.
\]
For \(D>0\) and \(X\ge10^{64}\), take
\begin{equation}\label{qband}
       A=\frac{S-0.98U}{D},\quad B=\frac{S-0.95U}{D}.
\end{equation}
Then \(0.99X<A<B<X\) and \(10^{-16}X<H<6\cdot10^{-16}X\), so the range conditions hold. Also \(H^2/(B\log^2 B)>10^{-32}X/\log^2 X>38784\) by monotonicity. A prime \(q\in(A,B]\) therefore exists. Once \(q>p_n\), we have exactly \(0.95U\le E=S-Dq<0.98U\).

\pnote{\textbf{Why the last prime is easier.} The width of \eqref{qband} is at least \(10^{-16}X\), independently of the length of the chain. For the penultimate prime, the required fraction can tend to zero so fast that Lemma \ref{band} no longer suffices.}
\pg{The initial examples}\spacingfactor{1.05}
\section{The cases from three to nine primes}\label{short}

\subsection*{Four examples requiring no hypothesis}
Put \(C=36979\cdot41729\cdot99689\) and
\[
 P=157521680413797391,\qquad Q=157521680413795097,
\]
\vspace{-5pt}
\[
 R_*=1550817487524135064839857939415041.
\]
Multiply each odd part by \(2^{13}\). The example for \(k=3\) also follows from Melfi \cite[Theorem~1]{M} with \(a=19\) and \(b=15\). Write \(M(E)=\sum_{d\mid N,\,d\le E}d\), and let \(q\) denote the largest prime factor. The final column is the deficit of \(N/q\).
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}clrrr@{}}
\toprule
\(k\)& Odd part & \(E\) & \(M(E)\) & \(2N/q-\sigma(N/q)\)\\
\midrule
3 & \(32749\cdot32783\) & 16672 & 16383 & 16366\\
4 & \(32587\cdot32987\cdot27860641\) & 17248 & 16383 & 632144\\
5 & \(CQ\) & 36448 & 16383 & 16\\
6 & \(CPR_*\) & 5715053425720972885504 & 2583198037105863414753 & 256\\
\bottomrule
\end{tabular*}\end{center}
For \(k\le5\) only the powers of two are at most \(E\). For \(k=6\) we have \(m_0<E<uP<R_*\) and \(2^{13}P<E\). Thus \(M(E)=S_0+16383P\). The inequalities \(0<M(E)<E\) and the last column prove the claims by Lemmas \ref{excess} and \ref{delete}. Appendix \ref{cert} certifies all the primes in the table.

\subsection*{A starting point for arbitrarily long chains}
The next four primes can be specified by small offsets. Starting from \(S_0\) as above and \(D_0=16\), use \(p_i=\fl{S_{i-1}/D_{i-1}}+r_i\) and update
\[
       S_i=(p_i+1)S_{i-1},\qquad D_i=p_iD_{i-1}-S_{i-1}.
\]
The following strict bounds use just integer arithmetic, with \(C_i,b_i\) as in Lemma \ref{cost}. In particular \(p_1=P\).
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}crcrcrr@{}}
\toprule
\(i\)&\(r_i\)&\(\log_{10}p_i\)&\(D_i\)&\(\log_{10}X_i\)& \(C_i>\)& \(b_i<\)\\
\midrule
1&16&\((17,18)\)&256&\((33,34)\)&\(10^{17}\)&\(0.00044\)\\
2&64&\((33,34)\)&16384&\((64,65)\)&\(10^{15}\)&\(0.007\)\\
3&347&\((64,65)\)&5685248&\((126,127)\)&\(10^{31}\)&\(10^{-17}\)\\
4&6&\((126,127)\)&29966336&\((252,253)\)&\(10^{44}\)&\(10^{-30}\)\\
\bottomrule
\end{tabular*}\end{center}
Hence the bound in \eqref{mass} stays below \(0.452\) through step four. Since \(p_{i+1}>2p_i\) for \(1\le i<4\), we have \(\sum 1/p_i\le2/p_1\) and \(\prod(1+1/p_i)<2\).

\subsection*{The next three cases under RH}
For \(k=7,8,9\), stop at \(n=k-5=2,3,4\), respectively. Since \(X_n>10^{64}\), take \(q\) from \eqref{qband}. Now \(X_n/U_n\ge S_0/(uD_n)>2000\), so \(q>U_n>p_n\). No divisor at most \(E\) involves \(q\). Their sum is bounded by \(F_{m_n}(U_n)<0.452U_n<E\). Lemmas \ref{excess} and \ref{delete} apply again, and \(m_nq\) has \(4+n+1=k\) distinct prime factors.

\pg{The penultimate prime}\spacingfactor{1.14}
\section{Choosing the prime just before the last one}\label{tuning}
For the rest of the proof assume RH and fix \(n=k-5\ge5\). We want to append \(p_5,\ldots,p_n\) above their thresholds and finish with \(q\) below \(X_n\). As the chain grows, \(q\) may fall below \(U_n\). The second cutoff in Section \ref{cuts} is designed for precisely this situation.

\subsection*{Turning the divisor condition into a prime interval}
Put \(U=U_n\). Let \(V\) be the cutoff \(W_n^{(e)}\) with \(e\) opposite to the parity of \(n\), and form the product of the earlier primes of the same parity as \(n\),
\[
 B_n=\prod_{\substack{j\le n-2\\ j\equiv n\pmod 2}}p_j .
\]
Then \(U=B_np_nV\). For example, \(B_7=p_1p_3p_5\) and \(V=up_2p_4p_6\). Since \(q\) will be close to \(X_n\), we want \(X_n\) close to \(B_np_n\). Write \(Z=X_{n-1}\). By \eqref{R} we have \(X_n/p_n\) close to \(Z/(p_n-Z)\). To make this last expression close to \(B_n\), we ask for
\begin{equation}\label{target}
    Z+0.99\,Z/B_n\ \le\ p_n\ \le\ Z+Z/B_n .
\end{equation}
Indeed, for \(p_n>10^3\) we obtain
\begin{equation}\label{sandwich}
 1\le \frac{X_n}{B_np_n}
     =\frac{(1+1/p_n)Z}{B_n(p_n-Z)}
 \le\frac{1+1/p_n}{0.99}<1.02 .
\end{equation}

\begin{lemma}[Finishing the construction]\label{finish}
Suppose the primes through \(p_n\) are increasing, at least doubling, and \(p_i>X_{i-1}\). Assume \eqref{target}, \(X_n\ge10^{64}\), and that the three normalized sums in Lemma \ref{cost} are below \(0.46\). Then \(m_nq\) satisfies Theorem \ref{main} for any prime \(q\) from \eqref{qband}.
\end{lemma}
\begin{proof}
The product bound in Section \ref{input} follows from doubling. Since \(0.99X_n<q<X_n\), equation \eqref{sandwich} yields
\[
       0.99<\frac{qV}{U}=\frac{q}{B_np_n}<1.02 .
\]
In particular \(q>p_n\) since \(B_n\ge2\). We have \(0.95U\le E<0.98U<qV\). Thus the divisors of \(m_nq\) at most \(E\) sum to at most
\[
       F_{m_n}(U)+qF_{m_n}(V)<0.46(1+1.02)U=0.9292U<E.
\]
Apply Lemmas \ref{excess} and \ref{delete}. The number of distinct primes is \(n+5\).
\end{proof}

\subsection*{What is left}
The challenge is to reach a pair \((Z,B_n)\) for which \eqref{target} contains a prime. The interval can be shorter than \(\sqrt Z\). We will vary the two primes immediately preceding \(p_n\), keeping track of the fact that changing \(p_{n-2}\) also changes \(B_n\).

\pg{Growth along the chain}
\section{How fast the thresholds should grow}\label{growth}

For a real exponent \(\beta\) write
\[
 I_\beta(X)=[X+X^\beta,X+2X^\beta],\qquad
 b=\frac8{15},\quad t=\frac38,\quad a=2-t=\frac{13}{8}.
\]
If \(n\ge6\), take \(p_5\in I_b(X_4)\). For \(6\le i<n\), take \(p_i\in I_t(X_{i-1})\). The last \(p_n\) always uses \eqref{target}. For now consider any choices in these ranges. We prove their existence below.

For \(\beta=b,t\), \(X\ge10^{250}\) and \(p\in I_\beta(X)\), equation \eqref{R} gives
\begin{equation}\label{growthbound}
        X^{2-\beta}/2\le R(X,p)\le1.01 X^{2-\beta}.
\end{equation}
Thus \(p_i<1.01 X_{i-1}\), including the last step since \(B_n>100\). The thresholds grow, and all primes at least double, by the table in Section \ref{short} and \eqref{growthbound}. By \eqref{sandwich}, \(X_n\ge10^{64}\).

\subsection*{Two competing requirements}
A wider interval makes a prime easier to find, but the next threshold grows more slowly. We can afford one step with \(b>1/2\), for which Lemma \ref{band} gives primes directly. Thereafter we need the faster growth supplied by \(t<1/2\). The reason for the precise choice of \(t\) appears in the next calculation.

\subsection*{Why the exponent \(13/8\) helps}
Write \(d_i=\log_{10}X_i\), \(\ell_i=\log_{10}p_i\) and \(G_i=\log_{10} C_i\). From \(0<\ell_i-d_{i-1}<0.01\) for \(i\ge5\) and \eqref{growthbound} we get the following bounds whenever the indices occur. The entries for \(d_i\) apply only before the last step.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
\(i\)&\(\ell_i\)& \(d_i\) if \(i<n\)&Lower bound for \(G_i\)\\
\midrule
5&\((252,254)\)&\((369,372)\)&\(252-34-127=91\)\\
6&\((369,373)\)&\((599,605)\)&\(369-18-65-254=32\)\\
7&\((599,606)\)& &\(599-34-127-373=65\)\\
\bottomrule
\end{tabular}
\end{center}
In replacing \(i\) by \(i+2\), precisely one extra prime enters the denominator of \(C_i\). Hence \(G_{i+2}-G_i=\ell_{i+2}-\ell_{i+1}-\ell_i\). If the logarithms grew in an exact ratio \(a\), this difference would be \((a^2-a-1)\ell_i\). We chose \(a\) just above the positive root of \(a^2-a-1=0\).

In fact \(e_i=\ell_{i+1}-a\ell_i\) has \(|e_i|<1\) for \(6\le i<n\) by \eqref{growthbound}, even if \(i+1=n\). For \(6\le i\le n-2\),
\[
 G_{i+2}-G_i=\ell_i/64+(a-1)e_i+e_{i+1}>\ell_i/64-3>2.
\]
All \(C_i>u\). Since \(b_i<2\cdot10^{14}/C_i\), the extra contribution to \eqref{mass} is at most
\[
  2\cdot10^{14}\left(10^{-91}+\frac{10^{-32}+10^{-65}}{1-10^{-2}}\right)<10^{-16}.
\]
Together with Section \ref{short} this gives all three bounds required by Lemma \ref{finish}.

\pg{The length of the target interval}
\section{How short can the target be?}\label{length}

The ratio \(Z/B_n\) in \eqref{target} has to meet two demands. It must be long enough to contain the intervals we use to test for primes. It must also be short enough that a test stays near \(Z\), even as \(B_n\) changes. We verify both with one estimate.

\begin{lemma}\label{parity}
Suppose \(p_1,\ldots,p_{n-1}\) have been chosen as in Section \ref{growth} and put \(Z=X_{n-1}\). For \(n\ge6\),
\begin{equation}\label{lengthbound}
        Z^{0.389}\le Z/B_n\le Z^{0.6}.
\end{equation}
For \(n=5,6\) one also has \(B_n\le Z^{0.44}\).
\end{lemma}
\begin{proof}
Set \(h_i=\log_{10} B_i\), with \(B_i\) defined as in Section \ref{tuning}. The initial values follow by adding the appropriate \(\ell_j\)'s.
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
 \(i\) & \(B_i\)&\(h_i\)&\(d_{i-1}\)\\
\midrule
 5 & \(p_1p_3\) & \((81,83)\)& \((252,253)\)\\
 6 & \(p_2p_4\) & \((159,161)\)& \((369,372)\)\\
 7 & \(p_1p_3p_5\)& \((333,337)\)& \((599,605)\)\\
\bottomrule
\end{tabular}
\end{center}
In particular \(h_i/d_{i-1}<0.44\) for \(i=5,6\). For \(i=6,7\) this ratio lies in \([0.4,0.611]\). We propagate this latter interval separately for even and odd indices. Its upper endpoint ensures \(1-0.611>t\), and its lower endpoint ensures \(a(1-0.4)<1\). These are the two strict inequalities needed for the final test in Section \ref{cover}.

Indeed \(h_{i+2}=h_i+\ell_i\). If \(6\le i\le n-2\), let \(d=d_{i-1}\ge369\). Two applications of \eqref{growthbound} give \(|d_{i+1}-a^2d|\le(1+a)\log_{10}2<0.8\). Since \(d<\ell_i<d+0.01\), the induction hypothesis gives
\[
 0.4<\frac{1.4d}{a^2d+0.8}
 \le\frac{h_{i+2}}{d_{i+1}}
 \le\frac{1.611d+0.01}{a^2d-0.8}<0.611.
\]
Taking \(i=n\) in the resulting ratio bound proves \eqref{lengthbound}.
\end{proof}

\subsection*{The cases \(k=10,11\)}
When \(n=5\), go directly to \eqref{target}. When \(n=6\), first choose any prime \(p_5\in I_b(X_4)\). Such a prime exists by Lemma \ref{band}. In fact for \(X\ge10^{250}\) the width \(H=X^b\) and right endpoint \(B=X+2X^b\) satisfy
\begin{equation}\label{firstbound}
    \frac{H^2}{B\log^2 B}\ge\frac{X^{1/15}}{8\log^2 X}>38784,
\end{equation}
and the other hypotheses follow from \(H/B\le X^{-7/15}\) and \(H>10^{100}\).

For both values of \(n\), \eqref{target} has width \(H=0.01Z/B_n\ge0.01Z^{0.56}\) and right endpoint \(B<2Z\). Here \(B_n>10^{81}\), so \(H/B<10^{-13}\). Thus Lemma \ref{band} applies since
\(H^2/(B\log^2 B)\ge10^{-4}Z^{0.12}/(8\log^2 Z)>38784\) for \(Z\ge10^{250}\).
Lemma \ref{finish} completes these two cases.
\pg{The choice of two primes}
\section{Reducing all remaining cases to one lemma}\label{assemble}

A short interval can contain too few primes. One could try to discard each poor choice of \(p\) by looking at the next threshold \(R(X,p)\). That works once, for the wider interval \(I_b(X)\). To go on indefinitely we look two steps ahead. We need many possible pairs, and we must control how many of them might lead to nearly the same point.

Fix \(c=0.002\). Call a real \(Y>1\) \emph{good} if \(I_t(Y)\) contains at least \(cY^t/\log Y\) primes, and \emph{poor} otherwise. Call \(X\) \emph{rich} if at least \(cX^t/(2\log X)\) primes \(p\in I_t(X)\) have good \(R(X,p)\). Goodness counts primes in one interval. Richness counts how often a prime leads to a good next interval.

\begin{lemma}[Two choices ahead]\label{choice}
Assume RH for the Riemann zeta function. Suppose either
\[
  \beta=b,\quad X\ge10^{250},
  \qquad\text{or}\qquad
  \beta=t,\quad X\ge10^{365}\ \text{and \(X\) rich}.
\]
Consider prime pairs satisfying
\[
 p\in I_\beta(X),\quad Y=R(X,p)\ \text{good},\quad
 v\in I_t(Y),\quad Z=R(Y,v).
\]
Then the following two assertions hold.
\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\topsep}{1pt}
\item Some \(p\in I_\beta(X)\) has rich \(R(X,p)\).
\item Assign to each pair any real \(w=w(p,v)\) with \(Z^{0.389}\le w\le Z^{0.6}\). For at least one pair, \([Z+0.99w,Z+w]\) contains a prime.
\end{enumerate}
\end{lemma}
The prime \(p\) in assertion 1 need not be the first prime of the pair in assertion 2. The freedom to take \(w=Z/B_n\) separately for each pair is essential. Changing \(p_{n-2}\) changes the product \(B_n\) as well as the threshold \(Z\).

\subsection*{Three examples of the second assertion}
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ccclll@{}}
\toprule
\(k\)&\(n\)&Start of assertion 2&Pair&\(B_n\)&Prime obtained\\
\midrule
12&7&\(X_4\)&\(p_5,p_6\)&\(p_1p_3p_5\)&\(p_7\)\\
13&8&\(X_5\)&\(p_6,p_7\)&\(p_2p_4p_6\)&\(p_8\)\\
14&9&\(X_6\)&\(p_7,p_8\)&\(p_1p_3p_5p_7\)&\(p_9\)\\
\bottomrule
\end{tabular*}
\end{center}

\subsection*{Proof of Theorem \ref{main} assuming Lemma \ref{choice}}
It remains to consider \(k\ge12\), so \(n=k-5\ge7\). If \(n=7\), use assertion 2 immediately at \(X_4\), with \(\beta=b\). The pair is \(p_5,p_6\), the product is \(B_7=p_1p_3p_5\), and the prime obtained from the interval is \(p_7\).

If \(n\ge8\), apply assertion 1 at \(X_4\) with \(\beta=b\). It supplies \(p_5\) with rich \(X_5>10^{369}\). Repeat assertion 1 with \(\beta=t\) until \(X_{n-3}\) is reached. For \(n=8\) no repetition is needed. Apply assertion 2 there with \(\beta=t\) and pair \(p_{n-2},p_{n-1}\).

In both cases \(Z=X_{n-1}\) and \eqref{lengthbound} holds for every candidate pair. Therefore assertion 2 gives \eqref{target} with the correct product \(B_n\). Section \ref{growth} and Lemma \ref{finish} complete the proof, subject only to Lemma \ref{choice}. \hfill\qedsymbol

\pg{Detecting intervals with few primes}
\section{The cost of a poor interval}\label{sparse}

Throughout the proof of Lemma \ref{choice} set
\[
 L=\log X,\qquad r=2-\beta,\qquad Y_0=X^r,\qquad Z_0=Y_0^a.
\]
Subscripts \(0\) denote reference sizes. Equation \eqref{growthbound} applied twice gives, even for real \(p,v\) in the indicated intervals,
\begin{equation}\label{ranges}
       Y_0/2\le Y\le1.01Y_0,\qquad Z_0/8\le Z\le2Z_0.
\end{equation}

\subsection*{A short test interval}
Take either \(A=Y_0\) or \(A=Z_0\). Put \(T=A^t\) and \(\delta=T/(10A)\). For \(A/8\le y\le3A\) the expected weighted count \(\delta y\) lies between \(0.0125T\) and \(0.3T\). Call such a \(y\) exceptional if
\[
       |\theta((1+\delta)y)-\theta(y)-\delta y|\ge0.004T.
\]
By \eqref{var} at \(x=3A\), the set \(\mathcal E_A\) of exceptional \(y\)'s satisfies
\begin{equation}\label{exception}
  \meas(\mathcal E_A)\le\frac{202\delta(3A)^2\log^2(3A)}{(0.004T)^2}
       \le 2\cdot10^8 A^{1-t}L^2 .
\end{equation}
Indeed \(A\le X^{a^2}\), so \(\log(3A)\le3L\), and \(\delta<10^{-13}\), \(3A\delta=0.3T>3\).

A poor \(z\in[A/8,2A]\) forces the whole test interval
\begin{equation}\label{test}
           [z+z^t,\ z+z^t+T/20]
\end{equation}
to lie in \(\mathcal E_A\). For any \(y\) in it, \(y\le3A\), and the increment \((y,(1+\delta)y]\) fits inside \(I_t(z)\) because \(T/20+0.3T<z^t\). Each prime there has logarithm at most \(2\log z\). Poor means that their total weight is at most \(2cz^t\le0.008T\), leaving discrepancy at least \(0.0045T\). The same test principle applies whenever all increments lie in a prime-free interval.

\subsection*{Getting started}
In both cases of Lemma \ref{choice} we claim that at least \(cX^\beta/(2L)\) primes \(p\) give good \(Y\). For \(\beta=t\) this is the hypothesis of richness. For \(\beta=b\), Lemma \ref{band} and \eqref{firstbound} give at least \(X^b/(4L)\) primes in the first interval.

Different integers \(p\) give \(Y\)'s separated by at least \(Y_0/(4X^b)>Y_0^t\), by differentiating \eqref{R} and using \(r(1-t)-b=23/60\). The left endpoint in \eqref{test} increases by at least the same amount. Hence tests from poor \(Y\)'s are disjoint. By \eqref{exception} their number is at most
\[
        4\cdot10^9 Y_0^{1-2t}L^2 < X^b/(8L).
\]
The last comparison uses \(b-r/4=1/6\) and \(X^{1/6}>3.2\cdot10^{10}L^3\) for \(X\ge10^{250}\). This proves the claim.

\pnote{\textbf{Why count pairs?} For the narrower interval the same disjointness argument would compare \(X^t\) available choices with a bound proportional to \(X^{a(1-2t)}\) times logarithms. Since \(a(1-2t)=13/32>3/8\), it gives no saving. The next step uses both \(p\) and \(v\).}

\pg{Counting overlapping intervals}
\section{How many pairs can lead to the same place?}\label{overlap}

In the second generation the tests need not be disjoint. Even distinct pairs can give identical \(Z\)'s. For fixed \(p,p'\), a near coincidence forces the integer points \((v,v')\) into a thin strip around a line. If the strip contains many such points, its slope must be close to a rational with a small denominator. We count the exceptional slopes by varying \(p'\).

\begin{lemma}\label{collision}
Set \(b=8/15\) and \(t=3/8\). Assume either \(\beta=b\) and \(X\ge10^{250}\), or \(\beta=t\) and \(X\ge10^{365}\). Put \(Y_0=X^{2-\beta}\). Consider any set of integer pairs \((p,v)\) with \(p\in I_\beta(X)\), \(Y=R(X,p)\), \(v\in I_t(Y)\) and \(Z=R(Y,v)\). Attach one interval to each pair so that intersection implies \(|Z-Z'|\le Y_0\). The number of ordered pairs of intersecting intervals, counted with their labels and including the diagonal, is at most
\begin{equation}\label{collisionbound}
                       10^8 X^{3\beta/2}Y_0^t .
\end{equation}
\end{lemma}
\begin{proof}
\textit{First fix \(p,p'\).} Put \(s=v-Y,\ s'=v'-Y'\) and \(\lambda=Y'(Y'+1)/(Y(Y+1))\). Subtracting the two formulas \eqref{R} and clearing denominators gives
\begin{equation}\label{affine}
 |s'-\lambda s|
 =\frac{|Z-Z'-Y+Y'|\,ss'}{Y(Y+1)}
 \le 200Y_0^{-1/4}.
\end{equation}
Indeed \(|Y-Y'|\le Y_0\), \(s,s'\le3Y_0^t\), and \(2t-1=-1/4\). For each integer \(v\) at most one integer \(v'\) is possible because twice the tolerance is less than one. If both \((v_1,v'_1)\) and \((v_2,v'_2)\) are matches with \(d=v_2-v_1>0\), subtraction gives
\[
  \|d\lambda\|\le |(v'_2-v'_1)-d\lambda|\le400Y_0^{-1/4},
\]
where \(\|\cdot\|\) denotes distance to the nearest integer.

Let \(H_0=\fl{X^{\beta/2}}\). If \(h\) is the smallest positive integer at most \(H_0\) with \(\|h\lambda\|\le400Y_0^{-1/4}\), admissible \(v\)'s are spaced by at least \(h\). There are at most \(4Y_0^t/h\) of them. If \(h\) does not exist, use \(4Y_0^t/H_0\) instead. These estimates include the possible extra endpoint since \(H_0\le Y_0^t\).

\textit{Now vary \(p'\) with \(p\) fixed.} Small values of \(h\) allow many matches but occur for few \(p'\). On the real interval \(I_\beta(X)\), \(0<\lambda<5\), and
\[
 -\frac{\mathrm d\lambda}{\mathrm dp'}
  =\frac{2Y'+1}{Y(Y+1)}\,\frac{X(X+1)}{(p'-X)^2}
  \ge \frac1{2Y_0}\frac{Y_0}{4X^\beta}>0.05X^{-\beta}.
\]
Hence \(\|h\lambda\|\le400Y_0^{-1/4}\) cuts out at most \(10h\) intervals of length at most \(16000X^\beta Y_0^{-1/4}/h\) each. They contain at most \(2\cdot10^5(h+X^\beta Y_0^{-1/4})\) integers altogether. For each class of least \(h\), multiply this by \(4Y_0^t/h\). Sum with \(\sum_{h\le H_0}1/h\le1+\log H_0\). There are also at most \(2X^\beta\) unclassified \(p'\)'s with at most \(4Y_0^t/H_0\) matches each. In all we have at most
\[
 8\cdot10^5Y_0^t\left[H_0+X^\beta Y_0^{-1/4}(1+\log H_0)\right]
       +8X^\beta Y_0^t/H_0
\]
matches for this \(p\). The bracket is at most \(2X^{\beta/2}\) since \(\beta/2-r/4\le-0.1\). Using \(H_0\ge X^{\beta/2}/2\) and summing over at most \(2X^\beta\) integers \(p\) gives \eqref{collisionbound}, with constant at most \(2(16\cdot10^5+16)<10^8\). The case \(p=p'\) is included in the class \(h=1\).
\end{proof}

\pg{Completing the prime selection}
\section{Too many failed choices give a contradiction}\label{cover}

We now prove Lemma \ref{choice}. Suppose that for each of the \(cX^\beta/(2L)\) or more primes with good \(Y\) from Section \ref{sparse}, at least \(cY^t/(2\log Y)\) primes \(v\in I_t(Y)\) lead to failure. The two meanings of failure are specified below. Since \(Y^t\ge Y_0^t/2\) and \(\log Y\le2L\), the number \(M\) of failing pairs satisfies
\[
 M\ \ge\ \frac{c^2}{16}\frac{X^\beta Y_0^t}{L^2}
       \ \ge\ 2\cdot10^{-7}\frac{X^\beta Y_0^t}{L^2}.
\]
Set \(T=Z_0^t,\ \delta=T/(10Z_0)\) and \(\ell=T/20\).

\subsection*{A common contradiction}
Suppose each failure gives a test interval of length \(\ell\) contained in \(\mathcal E_{Z_0}\), with overlap implying \(|Z-Z'|\le Y_0\). Let \(f\) be the sum of their indicator functions. The function \(f\) counts tests covering a point. Hence \(\int f=M\ell\). By expanding \(f^2\), each ordered pair of intersecting intervals contributes at most \(\ell\) to \(\int f^2\). Since \(f\) vanishes outside \(\mathcal E_{Z_0}\), we have
\[
    \left(\int f\right)^2\le\meas(\mathcal E_{Z_0})\int f^2 .
\]
Substituting the bound of Lemma \ref{collision} into this Cauchy--Schwarz inequality gives
\[
 \meas(\mathcal E_{Z_0})\ge\frac{(\int f)^2}{\int f^2}
 \ge\frac{M^2\ell}{10^8X^{3\beta/2}Y_0^t}
 \ge 2\cdot10^{-23}\frac{Z_0^t X^{\beta/2}Y_0^t}{L^4}.
\]
This contradicts \eqref{exception}. Indeed the required comparison is
\begin{equation}\label{margin}
       \frac{X^{\beta/2}Y_0^t}{Z_0^{1-2t}}=X^{\beta/2-r/32}>10^{31}L^6.
\end{equation}
The exponent is \(53/240\) for \(\beta=b\) and \(35/256\) for \(\beta=t\). At the respective starting values \(10^{250}\) and \(10^{365}\), the left side exceeds \(10^{49}\) and \(L<1000\). The ratio increases thereafter, since both exponents exceed \(6/L\).

\subsection*{First assertion. A rich next threshold}
If no \(p\) gives a rich \(Y\), each good \(Y\) supplies at least \(cY^t/(2\log Y)\) primes \(v\) with poor \(Z\). Use \eqref{test} at \(Z\). These tests lie within \(4T\) of \(Z\), and \(8T=8Y_0^{39/64}<Y_0\). Thus the overlap condition holds and the contradiction applies.

\subsection*{Second assertion. A prime in the prescribed interval}
Suppose every prescribed interval is prime-free. Each pair with good \(Y\) then fails. Use the test \([Z+0.99w,Z+0.99w+\ell]\). Since \(Z_0\ge10^{595}\) and \(0.389-t=0.014\),
\[
      0.01w\ge0.01(Z_0/8)^{0.389}>0.35T=\ell+0.3T .
\]
In particular \(\ell<0.01w\). Every test point \(y\) therefore satisfies
\(Z_0/8\le Z<y<Z+w\le2Z_0+(2Z_0)^{0.6}<3Z_0\).
Now \(\delta y\le0.3T\), so \(y+\delta y\le Z+0.99w+\ell+0.3T<Z+w\). Thus each increment lies in the prime-free interval and every test point is exceptional.

Each test point is within \((2Z_0)^{0.6}=2^{0.6}Y_0^{39/40}<Y_0/10\) of \(Z\). Overlap gives \(|Z-Z'|\le Y_0\) even for different \(w\)'s. The same contradiction proves assertion 2 and completes Theorem \ref{main}. \hfill\qedsymbol
\pg{Finite certificates}\spacingfactor{1.085}
\appendix
\section{Checking every prime in the construction}\label{cert}

This page certifies all \emph{explicit} primes. The primes chosen in intervals are covered by the proofs above. We use trial division, modular exponentiation and the following form of Pocklington's criterion \cite{Pocklington}.

For \(n>2\), let \(F\) be the product of the full powers in \(n-1\) of some known primes \(p\). Suppose \(F^2>n\), \(a^{n-1}\equiv1\pmod n\) and \(\gcd(a^{(n-1)/p}-1,n)=1\) for each such \(p\). For any prime divisor \(s\) of \(n\), the order of \(a\) modulo \(s\) divides \(n-1\) but divides none of the \((n-1)/p\). Thus \(F\) divides that order, which divides \(s-1\). This forces \(s>\sqrt n\), so \(n\) is prime.

Here \texttt{small} checks a base prime, \texttt{prove} implements the criterion, and \texttt{step} certifies \(kp+1\) from \(p\). The code runs on Python 3.8 or later without input or external packages. Run with assertions enabled. The four offsets reproduce Section \ref{short} exactly.

\begin{Verbatim}[fontsize=\small,baselinestretch=0.825,xleftmargin=7pt,formatcom=\color{ink}]
from math import gcd, isqrt
def small(n):
    assert n > 1 and all(n % d for d in range(2, isqrt(n)+1))
    return n

def prove(n, a, *factors):
    assert n > 2 and pow(a, n-1, n) == 1
    F = 1
    for p in set(factors):
        assert (n-1) % p == 0
        assert gcd(pow(a, (n-1)//p, n)-1, n) == 1
        r = n-1
        while r % p == 0:
            F *= p
            r //= p
    assert F*F > n
    return n

def step(p, k, a):
    return prove(k*p+1, a, p)

S, D = 2520346886620758000, 16
P = []
for r in (16, 64, 347, 6):
    p = S//D + r
    P.append(p)
    S, D = S*(p+1), D*p-S
p1, p2, p3, p4 = P
prove(p1, 15, small(208618645177))
z = step(small(487964808739), 1261318188, 5)
prove(p2, 3, z)
z = prove(440929943340409, 7, small(809), small(527407))
for k, a in [(166986270654, 6), (4, 2), (67238, 5), (187368224, 3)]:
    z = step(z, k, a)
prove(p3, 2, z)
z = small(660965156701)
for k, a in [(18139110, 6), (299290446988, 2), (2, 2), (8, 3),
             (31428721084976745544445634944, 3)]:
    z = step(z, k, a)
prove(p4, 2, z, small(774042721))
Q = prove(157521680413795097, 3, small(8831), small(411919))
R = prove(1550817487524135064839857939415041, 3, small(2))
for p in (32749, 32783, 32587, 32987, 27860641, 36979, 41729, 99689):
    small(p)
\end{Verbatim}
\pg{The analytic estimate under RH}\spacingfactor{1.115}
\section{From RH to the mean square estimate}\label{analytic}
\renewcommand{\theequation}{B.\arabic{equation}}\setcounter{equation}{0}

We prove Proposition \ref{variance} from RH. We assume standard complex analysis, including Hurwitz's theorem, differentiation of locally uniformly convergent sequences of holomorphic functions, and Hadamard factorization for entire functions of order at most one. We also use Fourier inversion, the transform of a Gaussian and elementary \(L^2\) theory. For the standard formulas for \(\Gamma\), \(\zeta\) and \(\xi\), see \cite{DLMF}.

The von Mangoldt function \(\Lambda(n)\) equals \(\log p\) if \(n=p^j\) for a prime \(p\) and \(j\ge1\), and zero otherwise. Write \(\psi(y)=\sum_{n\le y}\Lambda(n)\). The reason to count prime powers is the identity
\begin{equation}\label{euler}
 \zeta(s)=\sum_{n\ge1}n^{-s}=\prod_p(1-p^{-s})^{-1},\qquad
 -\frac{\zeta'}{\zeta}(s)=\sum_{n\ge1}\frac{\Lambda(n)}{n^s}
 \qquad(\Real s>1).
\end{equation}
Unique factorization and absolute convergence give the product. Logarithmic differentiation gives the second identity. As in Chirre and Hagen \cite[Sections~3--4]{CH}, we bound a mean square for \(\psi\) via the zeros of \(\zeta\), then remove higher prime powers. We use a smooth test function to justify the expansion over zeros.

\pdfbookmark[2]{B.1 The completed function}{zeroone}\subsection*{B.1 \quad The completed function}
Let \(\Phi(v)=\sum_{n\ge1}e^{-\pi n^2v}\). Expanding the periodic sum
\(\sum_{n\in\mathbb Z} e^{-\pi v(n+z)^2}\) in its Fourier series in real \(z\) gives coefficients \(v^{-1/2}e^{-\pi j^2/v}\) by the Gaussian integral. Evaluation at \(z=0\) yields
\[
  1+2\Phi(v)=v^{-1/2}\big(1+2\Phi(1/v)\big).
\]
For \(\Real s>1\), termwise integration gives
\(\int_0^\infty \Phi(v)v^{s/2}\dd v/v=\pi^{-s/2}\Gamma(s/2)\zeta(s)\).
Split at \(1\), use the identity above on \((0,1)\), and put \(v\mapsto1/v\) there. This gives
\begin{align*}
 \xi(s)&=(s-1)\pi^{-s/2}\Gamma(1+s/2)\zeta(s)\\
       &=\frac12+\frac{s(s-1)}2\int_1^\infty
        \Phi(v)\big(v^{s/2}+v^{(1-s)/2}\big)\frac{\dd v}{v}.
\end{align*}
Indeed the two elementary integrals before multiplication by \(s(s-1)/2\) give \(1/(s-1)-1/s\). The second line defines an entire function, symmetric under \(s\mapsto1-s\) and real on the real axis. On \(|s|\le R\) its modulus is at most \(\exp(O(R\log R))\) for \(R\ge2\), by \(\Phi(v)\le2e^{-\pi v}\) for \(v\ge1\) and the gamma integral.

Thus \(\xi\) has order at most one and \(\xi(0)=\xi(1)=1/2\). Writing \(\rho\) for its zeros, Hadamard factorization gives \(\sum_\rho|\rho|^{-2}<\infty\) and
\[
   \xi(s)=\tfrac12 e^{C_0s}\prod_\rho(1-s/\rho)e^{s/\rho}.
\]
Taking the logarithmic derivative off the zeros gives
\begin{equation}\label{had}
 \frac{\xi'}{\xi}(s)=C_0+\sum_\rho
       \left(\frac1{s-\rho}+\frac1\rho\right).
\end{equation}
\textbf{Formulation of RH.} We assume that every zero of \(\xi\) has the form \(\rho=1/2+i\gamma\) with \(\gamma\) real. All sums count multiplicities and include both signs of \(\gamma\). We verify below that this is equivalent to the usual statement about the zeros of \(\zeta\) in \(0<\Real s<1\).

\pg{The explicit formula with a test function}
\pdfbookmark[2]{B.2 The explicit formula}{zsec2}\subsection*{B.2 \quad Expressing a prime count in terms of zeros}

For \(\Real z>0\) we use the elementary logarithmic derivative formula
\begin{equation}\label{gamma}
 \frac{\Gamma'}{\Gamma}(z)
 =\lim_{N\to\infty}\left(\log N-\sum_{j=0}^{N-1}\frac{1}{z+j}\right).
\end{equation}
Substitute \(v=Nu\) in \(N^z\int_0^1u^{z-1}(1-u)^{N-1}\dd u\). The integral after substitution tends locally uniformly to \(\Gamma(z)\). For \(N\ge2\) and \(0<a\le\Real z\le b\), the integrand is bounded by \((v^{a-1}+v^{b-1})e^{-v/2}\). Integration by parts gives the original expression as \(N^z(N-1)!/\prod_{j=0}^{N-1}(z+j)\). These functions have no zeros. Since \(\Gamma(1)=1\), Hurwitz's theorem shows that \(\Gamma\) has none in this half-plane. Logarithmic differentiation now gives \eqref{gamma}.

\lead{The boundary of the critical strip}The formula for \(\xi\) in B.1 continues \(\zeta\) to \(\Real s>0\) with just a simple pole at \(1\). The Euler product excludes zeros for \(\Real s>1\). For the boundary we use the classical argument of de la Vallée Poussin \cite[Section~3.3]{Titchmarsh}. For \(\alpha>1\) and real \(\tau\), expand the logarithm of the product below by \eqref{euler}. Each term has the form \((3+4\cos u+\cos(2u))/(jp^{j\alpha})\), with \(u=j\tau\log p\) and \(j\ge1\). The numerator is \(2(1+\cos u)^2\), so
\[
  \zeta(\alpha)^3\,|\zeta(\alpha+i\tau)|^4\,|\zeta(\alpha+2i\tau)|\ge1 .
\]
If \(\zeta(1+i\tau)=0\) for \(\tau\ne0\), the left side would be \(O(\alpha-1)\) as \(\alpha\downarrow1\). Hence \(\xi\) has no zeros on or to the right of \(\Real s=1\), and symmetry treats \(\Real s\le0\). Inside the strip its zeros are precisely those of \(\zeta\).

\lead{The explicit formula}Set \(s=3+i\tau\). Differentiating the definition of \(\xi\) and using \eqref{had} and \eqref{gamma} at \(1+s/2\), we find, for a constant \(C_1\),
\begin{equation}\label{partial}
 -\frac{\zeta'}{\zeta}(s)
 = C_1+\frac1{s-1}
 +\sum_{j\ge1}\left(\frac1{2j}-\frac1{s+2j}\right)
 -\sum_\rho\left(\frac1{s-\rho}+\frac1\rho\right).
\end{equation}

Take a smooth \(g\) with compact support in \((0,\infty)\), extended by zero to the line, and write \(G(s)=\int_{\R} g(v)e^{sv}\dd v\). Repeated integration by parts gives rapid decay of \(G(3+i\tau)\) as \(|\tau|\to\infty\). Multiply \eqref{partial} by \(G(s)\) and integrate in \(\dd\tau/(2\pi)\). Fourier inversion transforms \(e^{-s v}\) into \(g(v)\), so a constant gives \(g(0)=0\), and a term \(1/(s-z)\) gives
\[
   \int_0^\infty g(v)e^{zv}\dd v,\qquad
   \text{since }\quad \frac1{s-z}=\int_0^\infty e^{-(s-z)v}\dd v
   \quad(\Real z<3).
\]
All exchanges are valid. The Dirichlet series \eqref{euler} is absolutely convergent. The paired gamma terms are bounded by \(|s|/(4j^2)\). Each paired zero term is bounded by
\[
 \frac{|s|}{|\rho|\,|s-\rho|}
 \le\frac{|s|(1+2|s|/5)}{|\rho|^2},
\]
using \(|s-\rho|\ge5/2\) and the triangle inequality. These majorants are summable after multiplication by \(|G(s)|\). Consequently
\begin{equation}\label{testformula}
 \sum_{n\ge1}\Lambda(n)g(\log n)
 =\int_0^\infty g(v)\left(e^v-\frac1{e^{2v}-1}\right)\dd v
   -\sum_\rho\int_0^\infty g(v)e^{\rho v}\dd v .
\end{equation}
Here \(\sum_{j\ge1}e^{-2jv}=1/(e^{2v}-1)\) on the support of \(g\).

\pnote{\textbf{What this identity says.} On the logarithmic scale the primes and their powers contribute a main term \(e^v\), a small correction, and an oscillating term for each zero. The smooth test avoids any convention about jumps at prime powers.}

\pg{Bounding the contribution from zeros}
\pdfbookmark[2]{B.3 An interval and its coefficients}{zsec3}\subsection*{B.3 \quad An interval and its coefficients}

Fix \(x,\delta\) as in Proposition \ref{variance}. Put \(h=\log(1+\delta)\) and
\[
    c_\gamma=\int_0^h e^{\rho v}\dd v
             =\frac{(1+\delta)^\rho-1}{\rho},\qquad
    B(y)=-\int_0^h\frac{\dd v}{y^2 e^{2v}-1}.
\]
For a smooth \(f\) supported compactly in \((\log 2,\log x)\), take
\(g(v)=\int_{v-h}^v f(u)\dd u\) in \eqref{testformula}. Interchanging the \(u,v\) integrals now integrates each exponential from \(u\) to \(u+h\). The left side counts \(e^u<n\le e^{u+h}\), with endpoints irrelevant in the integral. For example, the zero term becomes
\[
  \int g(v)e^{\rho v}\dd v
  =\int f(u)\left(\int_u^{u+h}e^{\rho v}\dd v\right)\dd u
  =c_\gamma\int f(u)e^{\rho u}\dd u .
\]
The main term is \(\delta e^u\). Thus, on \(2<y<x\),
\begin{equation}\label{weak}
  \psi((1+\delta)y)-\psi(y)-\delta y
   =B(y)-\sum_\gamma c_\gamma y^{1/2+i\gamma}
\end{equation}
in the sense of integration against smooth, compactly supported functions of \(y\). Indeed, to test against \(\phi(y)\dd y\), take \(f(u)=e^u\phi(e^u)\). Also \(|B(y)|\le2\delta/y^2\).

Equation \eqref{weak} expresses the change in \(\psi\) over an interval in terms of the zeros. For the classical pointwise version of von Mangoldt's explicit formula for \(\psi\), see Strömbergsson \cite[Theorem~13.1]{Strom}. The test function argument here avoids any choice of values at jumps.

\pdfbookmark[2]{B.4 Counting zeros}{zsec4}\subsection*{B.4 \quad How many zeros can contribute?}
Let \(s=3+i\tau\), \(W(\tau)=\log(5+|\tau|)\). Subtract \eqref{had} evaluated at \(1-\bar s\) from \eqref{had} at \(s\). The symmetry of \(\xi\) makes the difference \(2\Real(\xi'/\xi)(s)\). Dividing by two and using RH gives the identity in \cite[(2.4)]{CH} at \(\Real s=3\), with the bound proved below.
\begin{align}
 F(\tau)&=\sum_\gamma\frac{5/2}{25/4+(\tau-\gamma)^2}
   =\Real\frac{\xi'}{\xi}(s)\notag\\
 &=\Real\frac{\zeta'}{\zeta}(s)+\frac12\Real\frac{\Gamma'}{\Gamma}(1+s/2)
     -\tfrac12\log\pi+\frac2{4+\tau^2}\le W(\tau). \label{F}
\end{align}
For the inequality, \eqref{euler} gives
\(\left|\zeta'/\zeta\right|\le\sum_{m\ge2}(\log m)/m^3\le(\log2)/4+1/16<1/4\)
by integral comparison. For \(z=5/2+i\tau/2\), compare the real sum in \eqref{gamma} with the integral of \(v/(v^2+\tau^2/4)\) from \(5/2\) to \(N+5/2\). On each unit interval the error of the left sum is bounded by the variation there. The function is unimodal and bounded by \(2/5\), so the total error is at most \(4/5\). The integral is \(\log|z+N|-\log|z|\). Hence \(\Real(\Gamma'/\Gamma)(z)\le\log|z|+4/5\), which proves \eqref{F} using \(2|z|\le5+|\tau|\).

For \(r\ge10^{13}\), integrate \(F\) from \(-r-100\) to \(r+100\). Each zero with \(|\gamma|\le r\) contributes at least \(2\arctan40>3\). Consequently
\begin{equation}\label{zeros}
 \sum_{|\gamma|\le r}W(\gamma)
 \le\frac{2(r+100)}3\log(r+105)\log(r+5)<r\log^2r.
\end{equation}
The last comparison follows by bounding each enlarged factor by \(1.01\) times the corresponding unenlarged one.

\pg{The mean square bound}
\pdfbookmark[2]{B.5 An L2 estimate}{zsec5}\subsection*{B.5 \quad A square-integrable sum over the zeros}
Put \(T=3/\delta\) and \(L=\log T\), so \(30<L\le\log x\). Integrating \(v^{\rho-1}\) from \(1\) to \(1+\delta\) gives \(|c_\gamma|\le\delta\). The numerator in the quotient defining \(c_\gamma\) has modulus below 3. Thus
\[
 |c_\gamma|^2\le\frac{9}{\max(T,|\gamma|)^2}
          =\int_T^\infty\mathbf1_{\{|\gamma|\le r\}}\frac{18}{r^3}\dd r.
\]
By nonnegativity and \eqref{zeros},
\begin{equation}\label{weighted}
 \sum_\gamma |c_\gamma|^2 W(\gamma)
 \le18\int_T^\infty\frac{\log^2 r}{r^2}\dd r
 =6\delta(L^2+2L+2)<7\delta L^2.
\end{equation}

For any finite set of zero indices \(J\), put \(A_J(y)=\sum_{J}c_\gamma y^{1/2+i\gamma}\). With \(y=xe^u\) and \(P(u)=\sum_J c_\gamma x^{i\gamma}e^{i\gamma u}\), we have
\[
 \int_2^x |A_J(y)|^2\dd y
 =x^2\int_{\log(2/x)}^0 e^{2u}|P(u)|^2\dd u
 \le x^2\int_{\R}e^{-2|u|}|P(u)|^2\dd u .
\]
On \(u\le0\) the weight agrees with \(e^{2u}\). Its Fourier transform is the weight in Montgomery's work on pair correlation \cite{Montgomery},
\[
   \int_{\R} e^{-2|u|}e^{idu}\dd u=\frac1{2-id}+\frac1{2+id}=\frac4{4+d^2}.
\]
On expanding the finite square each pair contributes at most \(|c_\gamma c_{\gamma'}|\) times this kernel at \(d=\gamma-\gamma'\), with an overall factor \(x^2\). By \(2|zw|\le |z|^2+|w|^2\) and symmetry the result is at most
\[
 x^2\sum_{\gamma\in J}|c_\gamma|^2
       \sum_{\gamma'\in J}\frac4{4+(\gamma-\gamma')^2}
 \le \frac52 x^2\sum_{\gamma\in J}|c_\gamma|^2 W(\gamma).
\]
Indeed the inner sum is at most \((5/2)F(\gamma)\) term by term. By \eqref{weighted} this controls tails as well as initial sums. Hence the series in \eqref{weak} converges in \(L^2(2,x)\) to a function \(A\) with
\[
                \int_2^x |A(y)|^2\dd y\le(35/2)\delta x^2 L^2 .
\]
Its integrals against smooth test functions agree with the series in \eqref{weak}. By density, the centered increment equals \(B-A\) almost everywhere.

\pdfbookmark[2]{B.6 The remainder}{zsec6}\subsection*{B.6 \quad Endpoints and the small remainder}
The squared remainder integrates to at most \(4\delta^2\int_2^\infty y^{-4}\dd y=\delta^2/6\). On \([1,2]\) only the jump at 2 contributes, on a set of length at most \(2\delta\). The squared centered increment there integrates to at most \(4\delta\log^2 2+14\delta^2/3<3\delta\). Applying \(|B-A|^2\le2|A|^2+2|B|^2\) gives
\begin{equation}\label{psiend}
 \int_1^x|\psi((1+\delta)y)-\psi(y)-\delta y|^2\dd y
 \le36\delta x^2\log^2 x .
\end{equation}
\pg{Prime powers and formal verification}\spacingfactor{1.12}
\pdfbookmark[2]{B.7 From prime powers to primes}{zsec7}\subsection*{B.7 \quad From prime powers to primes}
The difference between the two increments is
\[
  P(y)=(\psi-\theta)((1+\delta)y)-(\psi-\theta)(y).
\]
To bound it, let \(C(y)\) count \emph{all} pairs of integers \(j,m\ge2\) with \(y<m^j\le(1+\delta)y\). Each prime power has weight at most \(2\log x\), so \(0\le P(y)\le2C(y)\log x\). We bound \(C\) in two ways.

First, \(j\le K=\fl{\log(2x)/\log2}\le4\log x\le2x^{1/6}\), since \((\log x)x^{-1/6}\) decreases for \(x\ge10^{13}\). For each \(j\) the interval of possible bases has length at most \(\delta x^{1/j}\). Counting squares separately gives
\[
     C(y)\le1+\delta\sqrt x+K(1+\delta x^{1/3})
           \le3(x^{1/6}+\delta\sqrt x).
\]
Second, there are at most \(\sqrt{2x}+K(2x)^{1/3}\le6\sqrt x\) possible pairs up to \(2x\). Each pair contributes only on \([m^j/(1+\delta),m^j)\), of length at most \(2\delta x\), so \(\int_1^x C(y)\dd y\le12\delta x^{3/2}\). Consequently
\begin{align*}
 \int_1^x P(y)^2\dd y&\le4\log^2 x\,\sup C\,\int_1^x C(y)\dd y\\
 &\le144(x^{-1/3}+\delta)\delta x^2\log^2x\le\delta x^2\log^2x .
\end{align*}
Subtracting \(P\) from the centered \(\psi\)-increment and using \eqref{psiend}, we obtain \eqref{var} with coefficient \(2\cdot36+2=74\) on the restricted range of Proposition \ref{variance}. Since \(74<202\), this proves the proposition. \hfill\qedsymbol

\lightline
\pdfbookmark[1]{Formal verification and credits}{credits}
\subsection*{Formal verification}
We formalized Theorem~\ref{main} in Lean 4.33.1 \cite{Lean} using Mathlib \cite{Mathlib}. The two declarations below both take Mathlib's \texttt{RiemannHypothesis} as an explicit hypothesis.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}ll@{}}
\toprule
Lean declaration & Conclusion under RH\\
\midrule
\texttt{RH470.expanded} & The factorization and divisor conditions for each \(k\ge3\).\\
\texttt{RH470.infinite\_family} & Infinitely many primitive weird numbers of this form.\\
\bottomrule
\end{tabular*}
\end{center}

The formal proof uses a variant of the argument. For instance, it obtains the mean square bound from a smoothed explicit formula using the first Riesz mean, whereas Appendix~\ref{analytic} uses test functions. The formalization verifies the theorem as stated. Individual estimates in the two proofs can differ.

The analytic part adapts code from Andrew V. Sutherland's project \cite{Sutherland}, including modules from \emph{Prime Number Theorem and More} \cite{PNT}, organized by Alex Kontorovich and Terence Tao. For comparison with the problem statement, the formalization also uses the definition of \texttt{PrimitiveWeird} from \emph{Formal Conjectures} \cite{FC}.

\pnote{\textbf{Use of AI.} OpenAI's ChatGPT and Codex drafted the manuscript under human direction. They also contributed substantially to the construction, proofs, computations and Lean formalization. GPT-6.3 Astra helped develop the choice of primes at two successive stages and the final interval.}
\pg{References}\spacingfactor{1.10}
\pdfbookmark[1]{References}{refs}\section*{References}
\begingroup\small
\renewcommand{\section}[2]{}%

\endgroup
\end{document}